\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[inner=1in,outer=1in,top=.86in,bottom=.86in]{geometry}
\usepackage{mathtools,amssymb,amsthm,microtype}
\usepackage{flafter}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{inkblue}{HTML}{244D68}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue,
  pdftitle={Thirty-two illuminating directions for centrally symmetric convex bodies in dimension four},
  pdfauthor={Andriy Prymak},
  pdfkeywords={illumination number, Hadwiger covering conjecture, centrally symmetric convex bodies, circumscribed parallelotopes, crosspolytopes}]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\intr}{int}
\DeclareMathOperator{\relint}{relint}
\newcommand{\R}{\mathbb R}
\newcommand{\cs}{C_*}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\title[Thirty-two illuminating directions in dimension four]{Thirty-two illuminating
directions for centrally symmetric convex bodies in \(\mathbb R^4\)}
\author[Andriy Prymak]{Andriy Prymak}
\address{Department of Mathematics, University of Manitoba, Winnipeg,
MB, R3T 2N2, Canada}
\email{prymak@gmail.com}
\urladdr{https://prymak.net}
\thanks{The author was supported by NSERC of Canada Discovery Grant
RGPIN-2026-06488.}
\date{December 2, 2026}

\begin{document}
\begin{abstract}
We show that every centrally symmetric convex body in four-dimensional
space can be illuminated by sixteen pairs of opposite directions.
After a suitable affine transformation, the body lies between the
crosspolytope \(\{x\mid\norm{x}_1\le1\}\) and the cube \([-1,1]^4\),
with every nonvertex point of the crosspolytope in the interior of
the body. This position is obtained by varying a minimum-volume
circumscribed parallelotope. Unless the body is itself a parallelotope,
the illuminating directions are determined by the thirty-two edge
midpoints of the cube, followed by small perturbations of seven
opposite pairs.
\end{abstract}
\maketitle

\section{Introduction}

A convex body is a compact convex set with nonempty interior. We write
\(\intr A\) and \(\partial A\) for the interior and boundary of a set
\(A\subset\R^n\). A nonzero vector \(d\) \emph{illuminates} a point
\(x\in\partial K\) of a convex body \(K\subset\R^n\) if
\(x+td\in\intr K\) for some \(t>0\).
The illumination number \(I(K)\) is the least number of directions
sufficient to illuminate every point of \(\partial K\).
Hadwiger's covering conjecture asks whether every convex body in
\(\R^n\) can be covered by \(2^n\) smaller positive homothetic copies of
itself \cite{Hadwiger}. In the illumination formulation of
Boltyanski \cite{Boltyanski}, this is equivalent to \(I(K)\le 2^n\).
A cube requires all \(2^n\) directions, since the signs of all the
coordinates of an illuminating vector are prescribed at each vertex.

Lassak \cite{Lassak} proved the sharp bound of eight for centrally
symmetric bodies in dimension three. A recent preprint of Aiger,
Har-Peled and \v Zu\v zi\'c \cite{AHZ} gives the bound of eight for
arbitrary three-dimensional convex bodies. In dimension four, Sun and
Vritsiou \cite{SV} proved the conjectured bound of sixteen under
invariance with respect to all coordinate hyperplane reflections.
With central symmetry alone we obtain the following result.

\begin{theorem}\label{th:main}
Every centrally symmetric convex body \(K\subset\R^4\) satisfies
\(I(K)\le 32\). The illuminating directions can be chosen in at most
sixteen opposite pairs.
\end{theorem}

Papadoperakis \cite{Pap} used the shadows of the interior of a body inside a
circumscribed parallelotope of minimum volume. Prymak and Shepelska
\cite{PS} extended his reduction to higher dimensions. In dimension
four, covering the two-dimensional skeleton of the cube together
with its facet contact points gave the bound of \(96\) for arbitrary
convex bodies. For centrally symmetric four-dimensional bodies, Arman,
Bondarenko and Prymak \cite{ABP} obtained \(72\) using lattice coverings
by translates of the maximum-volume inscribed ellipsoid. A recent
preprint of Pieck \cite{Pieck} gives \(60\) by placing the body in John's
position and constructing a covering of \(S^3\) by sixty spherical caps
of angular radius less than \(\pi/6\).

The number \(32=4\cdot2^3\) counts the edges of the four-dimensional
cube. To see why its edge midpoints are useful, place the body between
the coordinate crosspolytope and the cube. From a point of the cube,
take a step of the same size against the signs of its three largest
coordinates in absolute value, leaving the fourth coordinate fixed.
This gives one of the edge directions and allows
the distance traveled to depend on the point. The difficulty is to
turn contact with the crosspolytope into entry into the interior of the
body. Varying the facet normals of a minimum-volume circumscribed
parallelotope handles equalities at face centers.
Tilting edge directions toward their endpoints handles the cube
vertices. A vertex outside the body starts this last construction
without costing an additional direction.

\section{The directions determined by the cube edges}

For \(x=(x_1,\ldots,x_n)\in\R^n\), put
\(\norm{x}_1=\sum_{i=1}^n\abs{x_i}\), and write \(x\cdot y\) for the
Euclidean scalar product. The relative interior \(\relint A\) of a
convex set \(A\) is its interior within its affine hull.
A parallelotope is an invertible affine image of \([-1,1]^n\).
We translate the center of symmetry of \(K\) to the origin, so that
\(K=-K\). Illumination is invariant under invertible affine
transformations: the linear part of the transformation sends
illuminating directions to illuminating directions.

Write \(e_1,\ldots,e_4\) for the coordinate vectors and put
\[
 Q=[-1,1]^4,\qquad C=\{x\in\R^4\mid\norm{x}_1\le1\},\qquad
 \cs=C\setminus\{\pm e_1,\dots,\pm e_4\}.
\]
The vertex set of \(Q\) is \(V=\{-1,1\}^4\), and its set of edge midpoints is
\[
 E=\{a\in\{0,\pm1\}^4\mid a\text{ has exactly one zero coordinate}\}.
\]
We use outward labels for directions. For \(a\ne0\), the open convex set
\[
               U_K(a)=\intr K+(0,\infty)a
\]
is the shadow of \(\intr K\) in direction \(a\). A boundary point
\(x\in U_K(a)\) is illuminated by \(-a\). Membership in a shadow is
open jointly in \(x\) and \(a\), since a fixed witness \(x-ta\in\intr K\)
persists under small changes in either variable.

The facet centers and square centers of \(Q\), respectively, form the sets
\[
 Z_1=\{\pm e_i\mid 1\le i\le4\},\qquad
 Z_2=\{s e_i+t e_j\mid 1\le i<j\le4,\ s,t\in\{-1,1\}\}.
\]

\begin{lemma}\label{le:median}
For every \(x\in Q\setminus(Z_1\cup Z_2\cup V)\) there are \(a\in E\)
and \(t>0\) such that \(x-ta\in\cs\).
\end{lemma}
\begin{proof}
Order the absolute coordinates of \(x\) as
\(\alpha\ge\beta\ge\gamma\ge\delta\). Choose the zero coordinate of
\(a\) in the position of \(\delta\), and give its other coordinates the
signs of the corresponding coordinates of \(x\), with either sign at zero.
If \(\beta>0\), the median \(t=\beta\) of the three selected magnitudes gives
\begin{equation}\label{eq:median}
 \norm{x-\beta a}_1
   =(\alpha-\beta)+(\beta-\gamma)+\delta
   =\alpha-\gamma+\delta\le\alpha\le1 .
\end{equation}
Equality with \(1\) forces \(\alpha=1\) and \(\gamma=\delta\). The residual
then has absolute coordinates \((1-\beta,0,\beta-\gamma,\delta)\)
in the chosen ordering. With \(\beta>0\), an entry can equal \(1\) only for
\((\alpha,\beta,\gamma,\delta)=(1,1,0,0)\) or \((1,1,1,1)\). These are
the square centers and cube vertices. If \(\beta=0\), either \(x\in Z_1\)
or \(x\in\intr C\), in which case any sufficiently short step works.
\end{proof}

Once \(\cs\subset\intr K\), only the face centers and cube vertices
remain to be considered.

\section{A minimum-volume circumscribed parallelotope}

We first place \(K\) in a minimum-volume containing parallelotope.
Since $K=-K$, such a parallelotope may be assumed to have center at the origin. 

Let \(P=K^\circ\) be the polar body of \(K\), defined by
\[
 P=K^\circ=\{u\in\R^4\mid u\cdot x\le1\text{ for every }x\in K\}.
\]
Thus \(u\in P\) precisely when the slab \(\abs{u\cdot x}\le1\)
contains \(K\). Since \(K=-K\) is bounded and contains a neighborhood
of the origin, \(P\) is also an origin-symmetric convex body.
In particular, it is compact. The separation theorem gives the
bipolar identity
\[
 K=P^\circ=\{x\in\R^4\mid u\cdot x\le1\text{ for every }u\in P\}.
\]
Throughout the changes of position below, \(P\) denotes the polar
of the current body \(K\).

If an invertible matrix \(B\) has columns \(b_1,\ldots,b_4\in P\),
then
\[
 T_B=\{x\mid\abs{b_i\cdot x}\le1,\ 1\le i\le4\}
     =B^{-\mathsf T}Q,
 \qquad \operatorname{vol}_4(T_B)=\frac{16}{\abs{\det B}}.
\]
Every origin-centered parallelotope containing \(K\) has this form.
Here \(\operatorname{vol}_4\) denotes four-dimensional volume.
Compactness of \(P\) and its nonempty interior therefore give a
minimum-volume containing parallelotope. Choose one and apply a
linear transformation that sends it to \(Q\). Retain the notation
\(K,P\) for the transformed body and its polar.
Since \(K\subset Q\), the vectors \(\pm e_i\) belong to \(P\).
Minimality of the volume of \(Q\) gives
\begin{equation}\label{eq:det}
 \abs{\det(u_1,\ldots,u_4)}\le1,\qquad u_1,\ldots,u_4\in P.
\end{equation}
Replacing just the \(i\)th coordinate column by \(u\in P\) yields
\(\abs{u_i}\le1\), so \(P\subset Q\). Here we use \(K=P^\circ\):
polarity reverses inclusion, so \(C=Q^\circ\subset P^\circ=K\).
Consequently, \(C\subset K\subset Q\).

There may be several minimum-volume containing parallelotopes.
We use this freedom to arrange an additional condition on the
supporting normals at the contact points \(e_i\).

\begin{lemma}\label{le:position}
The body \(K\) can be placed so that \(Q\) is a minimum-volume
containing parallelotope and
\begin{equation}\label{eq:contact}
 e_i\in\relint F_i,\qquad F_i=\{u\in P\mid u_i=1\},
 \qquad 1\le i\le4.
\end{equation}
\end{lemma}
\begin{proof}
Start with the position just described. Fix \(i\), choose
\(w\in\relint F_i\), and put \(d=w-e_i\). For \(0\le t\le1\), let
\[
 M_t=I+t d e_i^{\mathsf T},\qquad
 K_t=M_t^{\mathsf T}K,\qquad P_t=K_t^\circ=M_t^{-1}P,
\]
where \(I\) is the identity matrix. Since \(d_i=0\), we have
\(\det M_t=1\) and \(M_t^{-1}=I-t d e_i^{\mathsf T}\).
The columns of \(M_t\) are the coordinate vectors, with \(e_i\)
replaced by \((1-t)e_i+tw\in P\). The identity \(K=P^\circ\)
therefore gives \(K_t\subset Q\).
The transformation preserves volume; consequently \(Q\) remains
a minimum-volume containing parallelotope for \(K_t\). In particular,
the preceding argument gives \(P_t\subset Q\) for all \(0\le t\le1\).

Let \(F_j(t)=\{u\in P_t\mid u_j=1\}\). For \(0<t<1\), the point
\(M_t e_i=(1-t)e_i+tw\) lies in \(\relint F_i\), and
\(M_tF_i(t)=F_i\). Thus \(e_i\in\relint F_i(t)\).
We check that conditions already obtained for the other indices
are preserved. For \(j\ne i\),
\[
 M_tF_j(t)=G_j(t),\qquad
 G_j(t)=\{u\in P\mid u_j-tw_j u_i=1\}.
\]
Both \(u_j\) and \(u_j-w_j u_i\) are bounded above by one on \(P\),
because \(P\subset Q\) and \(P_1\subset Q\). Equality in their strict
convex combination therefore gives
\(G_j(t)=F_j\cap G_j(1)\). This is a face of \(F_j\) containing
\(e_j\). If \(e_j\in\relint F_j\), it follows that \(G_j(t)=F_j\).
Since \(M_te_j=e_j\), we obtain \(e_j\in\relint F_j(t)\).
Treating the four indices in succession proves the lemma.
\end{proof}

Use the position in Lemma~\ref{le:position}. Inserting \(u,v\in P\)
into coordinate columns \(i,j\) in \eqref{eq:det}, and keeping the
other columns fixed, gives
\begin{equation}\label{eq:minor}
             \abs{u_i v_j-u_j v_i}\le1,\qquad i\ne j.
\end{equation}

\begin{lemma}\label{le:cross}
No point of \(P\) has two coordinates of absolute value one.
Consequently, \(\cs\subset\intr K\).
\end{lemma}
\begin{proof}
Suppose \(u_i=s\) and \(u_j=t\), where \(s,t\in\{-1,1\}\) and \(i\ne j\).
By \eqref{eq:contact} and symmetry, \(s e_i\) lies in the relative
interior of the face \(u_i=s\). The segment from \(u\) to \(s e_i\)
can be extended a little farther within that face. Thus
\(z=s e_i-\varepsilon(u-s e_i)\in P\) for some \(\varepsilon>0\).
But \(z_i=s\), \(z_j=-\varepsilon t\), and
\(\abs{z_i u_j-z_j u_i}=1+\varepsilon\), contradicting \eqref{eq:minor}.

It remains to consider \(x\in C\) with \(\norm{x}_1=1\) and at least two
nonzero coordinates. If \(x\in\partial K\), the identity
\(K=P^\circ\) and compactness of \(P\) imply that some \(u\in P\)
satisfies \(u\cdot x=1\). Equality in
\(u\cdot x\le\sum_i\abs{x_i}=1\) forces
\(u_i=\operatorname{sgn}(x_i)\) at every nonzero coordinate. This
contradicts the first assertion. Points of \(\intr C\) already lie in
\(\intr K\).
\end{proof}

\section{The centers of the squares and facets}

By \eqref{eq:minor}, the width of \(F_k\) in any coordinate \(i\ne k\) is at most one,
since for \(u,v\in F_k\) the relevant minor is \(v_i-u_i\).
The failure of two edge directions at a face center will force the
sum of two such coordinates to have range exactly \([-1,1]\).
Varying a facet normal while preserving the volume of the containing
parallelotope shifts this interval and eliminates the equality.

\begin{proposition}\label{pr:centers}
The position in Lemma~\ref{le:position} can be chosen so that
\(Z_1\cup Z_2\subset\bigcup_{a\in E}U_K(a)\).
In that position,
\begin{equation}\label{eq:punctured}
                       Q\setminus V\subset\bigcup_{a\in E}U_K(a).
\end{equation}
\end{proposition}
\begin{proof}
For any \(x\in\R^4\) and \(a\ne0\), separation and the identity
\(K=P^\circ\) give
\begin{equation}\label{eq:separation}
 x\notin U_K(a)\quad\Longleftrightarrow\quad
 \text{there is }u\in P\text{ with }u\cdot x\ge1
                                \text{ and }u\cdot a\le0 .
\end{equation}
Indeed, if \(u\) has these properties, then \(u\cdot(x-ta)\ge1\) for
every \(t>0\). Conversely, separate \(x\) from the open convex shadow.
The separating functional is nonpositive on \(a\), since the shadow
contains a positive ray from every point of \(\intr K\). Its supremum
on the shadow equals its support value on \(K\), which is positive.
Normalizing this value to one gives the required \(u\).

Fix a square center \(f=s e_i+t e_j\) and an index \(k\notin\{i,j\}\).
Set \(g(u)=u\cdot f\). Its range on \(F_k\) has width at most two.
Suppose either \(f\) or \(e_k\) is missed by all the edge shadows.
If \(f\) is missed, apply \eqref{eq:separation} with \(x=f\) and
\(a=f\pm e_k\). In either case, \(g(u)\ge1\) and
\(g(u)\pm u_k\le0\) force \(g(u)=1\) and \(u_k=\mp1\). By symmetry,
\(g\) takes both values \(1\) and \(-1\) on \(F_k\). If \(e_k\) is missed,
the choices \(x=e_k\), \(a=e_k\pm f\) give points in \(F_k\) with
\(g(u)\le-1\) and \(g(u)\ge1\), respectively. In both cases the
width bound yields
\begin{equation}\label{eq:range}
                         g(F_k)=[-1,1].
\end{equation}

Choose \(w\in\relint F_k\) with \(g(w)>0\). For example, take the
midpoint of \(e_k\) and a maximizer of \(g\) on \(F_k\). Put
\(d=w-e_k\) and, for \(0<\tau<1\), apply the volume-preserving shear
\[
 M=I+\tau d e_k^{\mathsf T},\qquad
 K'=M^{\mathsf T}K,\qquad P'=(K')^\circ=M^{-1}P.
\]
The proof of Lemma~\ref{le:position} shows that \(Q\) remains a
minimum-volume containing parallelotope and that \eqref{eq:contact}
is preserved. Since \(d_k=0\),
\(M^{-1}=I-\tau d e_k^{\mathsf T}\). Hence the new \(k\)th contact
face is \(F'_k=F_k-\tau d\), and \eqref{eq:range} gives
\[
                      \max_{F'_k} g=1-\tau g(w)<1 .
\]
This one strict inequality covers both centers. Failure at \(f\)
for the ray \(f-e_k\) would require a point of \(F'_k\) with
\(g(u)=1\). Failure at \(e_k\) for the opposite ray \(e_k-f\) would
require \(u\in F'_k\) with \(g(u)\ge1\).

Every previously covered center stays covered for sufficiently small
\(\tau>0\). In fact, a witness \(x-ra\in\intr K\) with \(r>0\)
remains in \(\intr K'\), since \(M^{-\mathsf T}(x-ra)\to x-ra\) as
\(\tau\downarrow0\). There are only finitely many centers to preserve.
For a missed square choose any complementary \(k\), and for a missed
facet center choose any square \(f\) supported off \(k\), taking
opposites if necessary. Each step covers a new opposite pair and
preserves those already covered. There are twelve opposite pairs of
square centers and four of facet centers. This proves the first
assertion. Lemmas~\ref{le:median} and~\ref{le:cross} now give
\eqref{eq:punctured}.
\end{proof}

\section{Perturbation at the cube vertices}

Every edge direction has a zero coordinate, so a ray in that direction
from a cube vertex stays in a supporting hyperplane of \(Q\). Tilting
the midpoint \(a\) of an edge \(pq\) toward \(q\) puts \(q\) in its shadow
(Figure~\ref{fig:tree}). Start from a vertex outside \(K\) and work along
a tree, tilting each edge toward its child. At the parent, another
direction already protects a neighborhood whenever the parent belongs
to \(K\). At the child, the tilt improves \eqref{eq:median} wherever
that edge is needed.

\begin{figure}[htbp]
\centering
\begin{minipage}[c]{.38\linewidth}
\centering
\begin{tikzpicture}[scale=1.13,line cap=round,line join=round,font=\small]
 \coordinate (r) at (0,0);       \coordinate (d) at (1.40,0);
 \coordinate (p) at (0,1.30);    \coordinate (q) at (1.40,1.30);
 \coordinate (b) at (.55,.51);   \coordinate (f) at (1.95,.51);
 \coordinate (g) at (.55,1.81);  \coordinate (h) at (1.95,1.81);
 \draw[black!36] (r)--(d)--(q)--(p)--cycle (b)--(f)--(h)--(g)--cycle
       (r)--(b) (d)--(f) (p)--(g) (q)--(h);
 \draw[inkblue,line width=1.45pt] (b)--(r)--(d)--(f)
       (r)--(p)--(q) (p)--(g)--(h);
 \foreach \v in {r,d,p,q,b,f,g,h} \fill[inkblue] (\v) circle (1.6pt);
 \draw[inkblue,fill=white,line width=1.0pt] (r) circle (2.4pt);
 \node[below left,inner sep=1pt] at (r) {\(v_0\)};
 \node[left] at (p) {\(p\)};
 \node[below right,inner sep=1.6pt] at (q) {\(q\)};
\end{tikzpicture}
\end{minipage}\hspace{.025\linewidth}
\begin{minipage}[c]{.54\linewidth}
\centering
\begin{tikzpicture}[x=2.20cm,y=1.30cm,line join=round,font=\small]
 \draw[black!40] (-1,-1) rectangle (1,1);
 \filldraw[fill=inkblue!10,draw=inkblue!72]
   (-.33333,0)--(0,1)--(.33333,0)--(0,-1)--cycle;
 \node[inkblue] at (0,-.32) {\(C\)};
 \draw[densely dashed,black!65,-{Stealth[length=4pt]}] (1,1)--(0,1);
 \draw[inkblue,line width=1.05pt,-{Stealth[length=5pt]}] (1,1)--(0,.79);
 \draw[black!55,line width=.3pt] (-.17,.79)--(-.025,.79);
 \foreach \x/\y in {1/1,1/.21,1/0,1/-1,0/1,0/.79}
      \fill (\x,\y) circle (1.25pt);
 \node[above] at (0,1) {\(q-a\)};
 \node[left,inner sep=1.5pt] at (-.17,.79) {\(q-a_\varepsilon\)};
 \node[right] at (1,1) {\(q\)};
 \node[right,inner sep=2pt] at (1,.27) {\(a_\varepsilon\)};
 \node[right,inner sep=2pt] at (1,-.04) {\(a\)};
 \node[right] at (1,-1) {\(p\)};
\end{tikzpicture}
\end{minipage}
\caption{The heavy edges form a spanning tree in a cubical facet of
\(Q\) (left). In the plane spanned by \(a\) and \(q-p\) (right),
a step of \(-a\) from \(q\) reaches a vertex of \(C\). Tilting \(a\)
toward \(q\) moves the endpoint into \(\intr C\).}
\label{fig:tree}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Use the position of Proposition~\ref{pr:centers}. If all cube vertices
belong to \(K\), then \(K=Q\) by convexity and \(K\subset Q\).
The sixteen sign vectors illuminate \(Q\) and form eight opposite pairs.
Otherwise choose \(v_0\in V\setminus K\). By symmetry \(-v_0\notin K\)
as well. In the cubical facet \(x_1=(v_0)_1\), take a spanning tree of
its eight vertices rooted at \(v_0\). Take the negative tree in the
opposite facet. Together these trees contain every vertex of \(Q\).

Process the seven nonroot vertex pairs in an order in which every
parent precedes its children. Initially the two roots have neighborhoods
disjoint from \(\partial K\), and \eqref{eq:punctured} gives coverage
elsewhere except possibly at the remaining vertices. Inductively, the
current shadows cover \(\partial K\) except possibly at unprocessed
vertices, and every edge previously changed has both endpoints processed.

Let \(q\) be a child of a processed parent \(p\), let \(k\) be the
coordinate in which they differ, and put \(a=(p+q)/2\).
The pair \(a,-a\) is still unchanged. Replace it by
\[
       a_\varepsilon=a+\varepsilon q_k e_k,\qquad
       -a_\varepsilon,\qquad 0<\varepsilon<1/4 .
\]
Since \(q-a_\varepsilon=(1-\varepsilon)q_k e_k\in\intr C\),
the new shadow contains \(q\), and its opposite contains \(-q\).

To check nearby points, fix a cube vertex \(w\) and consider the
neighborhood in \(Q\) given by \(w_i x_i>3/4\) for every \(i\).
The midpoint selected in Lemma~\ref{le:median} in this neighborhood
always belongs to an edge incident with \(w\), and its parameter
satisfies \(3/4<\beta\le1\). Away from \(w\) the resulting point
of \(C\) belongs to \(\cs\). At an unprocessed vertex other than
\(q,-q\), all its incident edges are still unchanged, so its punctured
neighborhood remains covered. At \(q\), the only incident edge being
changed is \(pq\). When the median selects another incident edge its
witness persists. When it selects \(pq\), the \(k\)th coordinate
has sign \(q_k\) and magnitude greater than \(3/4\).
The tilt decreases its residual magnitude by \(\beta\varepsilon\).
All other residual coordinates are unchanged, so
\[
 \norm{x-\beta a_\varepsilon}_1
      =\norm{x-\beta a}_1-\beta\varepsilon<1 .
\]
This covers the neighborhood of \(q\), and symmetry treats \(-q\).

Every previously processed vertex on \(\partial K\) has a neighborhood
protected by a direction other than \(a,-a\). Indeed, the zero
\(k\)th coordinate prevents either old ray from covering any vertex
of \(Q\). A processed vertex outside \(K\) has a neighborhood disjoint
from \(\partial K\). Remove all these vertex neighborhoods, including
those of the new and unprocessed vertices, from \(\partial K\). The
remainder is compact and was covered before the change. Joint openness
of the shadows and a finite subcover preserve coverage there for all
sufficiently small \(\varepsilon>0\). The vertex neighborhoods above
work for every \(0<\varepsilon<1/4\), so we can now choose such
an \(\varepsilon\) and complete the induction step.

After the seven paired changes, all of \(\partial K\) is illuminated.
The family still consists of sixteen opposite pairs. Applying the inverse
linear change of coordinates to the directions proves the result for
the original body.
\end{proof}

\section*{Acknowledgements}
ChatGPT (OpenAI) was used to find the argument and edit the text.
The author suggested the methodology and fully verified the proof.

\end{document}